\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[width=152mm,height=235mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{marine}{RGB}{26,71,102}
\hypersetup{colorlinks=true,allcolors=marine,pdftitle={CGI 81 — When Can Infinite Branching Fit in Euclidean Space? A Sharp Criterion Beyond Covering Numbers},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newcommand{\R}{\mathbb R}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\cP}{\mathcal P}
\newcommand{\sD}{\mathsf D}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\dist}{\operatorname{dist}}
\numberwithin{equation}{section}
\title[Infinite branching in Euclidean space]{CGI 81 --- When Can Infinite Branching Fit in\\
Euclidean Space? A Sharp Criterion\\ Beyond Covering Numbers}
\author{Rui Hao}
\date{}
\begin{document}
\begin{abstract}
Two compact ultrametric spaces can have identical covering numbers
at every radius while only one admits a continuous distance-nondecreasing
placement in a given Euclidean dimension. We characterize the compact
ultrametric spaces that are Lipschitz images of compact subsets of
$\mathbb R^d$. A recursion on the tree of balls determines the minimum
source diameter for a $1$-Lipschitz surjection up to factors depending
only on $d$. The same bounds hold for bijections. For two families with
identical covering numbers we obtain distinct critical exponents $1/d$
and $1$, including sharp orders for finite truncations at both endpoints.
In dimension at least two we realize each automorphism of a spherically
homogeneous tree of finite recursive cost by a continuously differentiable
motion with controlled speed and separation. For compatible complex roots
over the circle this yields the optimal order of the radius of a single
complex reading throughout a full turn.
\end{abstract}
\maketitle
\begin{center}
\small This is the eighty-first paper in the series \emph{Complex Geometry of Integers}.
\end{center}

\section{The source diameter}

\subsection*{Two trees with the same covering numbers}
Start with one cell. In the first tree every cell splits into four at
each step. In the second tree only one cell continues to split. It leaves
three singletons at the first step, twelve more at the second and
forty-eight more at the third. At step $j$ it leaves $3\cdot 4^{j-1}$
new singletons and one continuing cell. Both partitions therefore have
$4,16,64,\ldots,4^j,\ldots$ cells. Give two points first separated at step
$j$ the distance
\[
                  \delta_j=\frac{2^{-j}}{j+1}.
\]
The covering numbers agree at every radius. We seek a continuous
placement of each space in a bounded part of the plane that keeps
every pair at least its prescribed distance apart.

Only the second tree admits such a placement. Through $J$ levels the
first tree requires diameter of order $\log(J+1)$, whereas a bounded
diameter suffices for the second even in the limit. The difference lies
in which cells incur the next separation cost. Proposition~\ref{prop:pair}
identifies the two thresholds when the exponent of $j+1$ varies.

A related question in the Complex Geometry of Integers (CGI) concerns
a tower of compatible roots. As the base point travels around the unit
circle, all the branches change labels together. Section~\ref{sec:cgi}
determines how much room one complex coordinate needs to keep them
apart throughout this motion.

\subsection*{The general criterion}
Let $(X,r)$ be a nonempty compact ultrametric space and fix a positive
integer $d$. Define
\[
 \sD_d(X)=\inf\{\diam K: K\subset\R^d\text{ compact},\
      f:K\to X\text{ onto},\ \Lip(f)\le1\}.
\]
The infimum of an empty set is infinity. Write $\sD_d^{\,\mathrm{bij}}(X)$
when $f$ must be a bijection. By compactness this extra condition is
equivalent to asking for a continuous $g:X\to\R^d$ satisfying
\begin{equation}\label{eq:lower}
                 |g(x)-g(y)|\ge r(x,y)
\end{equation}
and minimizing the diameter of its image. Here $|\cdot|$ is Euclidean
distance. We impose no upper Lipschitz bound on $g$.

Round each positive distance up to the next power of two, leaving powers
of two unchanged. The resulting ultrametric $\widehat r$ satisfies
$r\le\widehat r\le2r$. The root of its ball tree represents $X$. A
nonsingleton node $v$ represents a compact set $X_v$ of rounded diameter
$h_v$. Its children are the classes of $\widehat r<h_v$ in $X_v$.
There are finitely many by compactness. A singleton is a leaf of height
zero. Along each edge $v\to w$ the heights satisfy $h_w\le h_v/2$.

At depth $m$ stop and assign value zero to all terminal vertices, including
earlier leaves. At other vertices use the recursion
\begin{equation}\label{eq:rec}
       P_m(v)=\left(\sum_{v\to w}(P_m(w)+h_v)^d\right)^{1/d}.
\end{equation}
Write $P(v)=\lim_{m\to\infty}P_m(v)$ and $P_d(X)=P(o)$ for the value at
the root $o$. These increasing limits may be infinite.

\begin{theorem}\label{th:main}
For every compact ultrametric space,
\begin{equation}\label{eq:main}
       c_d P_d(X)\le \sD_d(X)\le \sD_d^{\,\mathrm{bij}}(X)
                         \le C_d P_d(X)
\end{equation}
with positive constants depending only on $d$.
More precisely, if $P_d(X)<\infty$ and a nonempty compact set
$\Omega\subset\R^d$ has volume at least $(C'_dP_d(X))^d$, there is a
continuous $g:X\to\Omega$ satisfying \eqref{eq:lower} with $\vol(g(X))=0$.
\end{theorem}

In particular, if $X$ is a Lipschitz image of any compact subset of
$\R^d$, it is a bijective Lipschitz image of a compact subset of
\emph{every} positive-volume compact set in $\R^d$, after allowing a change
of Lipschitz constant. This is an existence assertion about a new map.
The original surjection need not supply a continuous section.

\subsection*{Background}
Balka and Keleti \cite{BK} study Lipschitz images of compact metric spaces.
Their Theorem 1.5 gives a sufficient condition under a strict dimension
inequality, and their Theorem 1.12 characterizes H\"older images of compact
subsets of the line. In particular the case of a real source has a
criterion for general compact targets. Our result treats ultrametric
targets in each fixed Euclidean source dimension, including the critical
case.

The recursive volume lower bound has a direct antecedent in
B\u adoiu, Chuzhoy, Indyk and Sidiropoulos \cite[Lemma~1]{BCIS}.
Their work and the partition methods of de Berg, Onak and Sidiropoulos
\cite{BOS} address the distortion of finite ultrametric embeddings.
Luukkainen and Movahedi-Lankarani \cite{LM} characterize Euclidean
bi-Lipschitz embeddability by Assouad dimension. For \eqref{eq:main}
the new issue is whether the recursive lower bound alone suffices for
a small source, even for a compact infinite target. We allow the regions
assigned to subtrees to be disconnected. This makes a volume estimate
possible but requires a separate argument to obtain continuity.

For homogeneous trees we give a simultaneous upper bound on the diameters
of all subtrees. In dimension at least two it holds throughout a motion
realizing any prescribed tree automorphism. The construction uses routing
by matchings \cite{ACG}. It applies in particular to the cyclic permutation
of compatible roots over a moving point of the circle.

\section{The lower bound and the tail of the recursion}

\begin{proof}[Lower bound in Theorem~\ref{th:main}]
Given a source $K$ and map $f$, truncate the tree at depth $m$.
For each terminal node pick one element of $K$ mapping into that node.
Let $E_v$ be the finite set of points selected below $v$. For this
truncation only, put $a_v=0$ at terminal nodes and $a_v=h_v/5$ elsewhere.
For the closed Euclidean ball $B_t$ of radius $t$ set
\[
 b_v=\left(\frac{\vol(E_v+B_{a_v})}{\vol(B_1)}\right)^{1/d}.
\]
Points from different children of $v$ are at distance at least $h_v/2$.
Their $a_v$-neighbourhoods are disjoint. The Brunn--Minkowski inequality,
applied separately within each child as in \cite{BCIS}, gives
\[
 b_v^d\ge\sum_{v\to w}(b_w+a_v-a_w)^d
       \ge\sum_{v\to w}(b_w+h_v/10)^d .
\]
Hence $b_o\ge P_m(o)/10$. On the other hand $b_o\le\diam K+h_o/5$
and $h_o\le2\diam K$. Letting $m$ tend to infinity gives
$P_d(X)\le14\diam K$.
\end{proof}

\begin{lemma}\label{lem:tail}
If $P(o)<\infty$, then
\begin{equation}\label{eq:tail}
                  \lim_{m\to\infty}\sum_{|v|=m}P(v)^d=0 ,
\end{equation}
where $|v|$ denotes depth. If the terminal values at depth $m$ in
\eqref{eq:rec} are changed from zero to $b_v\ge0$, the root value
increases by at most $(\sum_{|v|=m}b_v^d)^{1/d}$.
\end{lemma}

\begin{proof}
For each edge define
$e_{vw}=(P(w)+h_v)^d-P(w)^d$. The finite version of this quantity,
computed with $P_m$ and set equal to zero below the truncation, increases
to $e_{vw}$. Telescoping gives the finite sum $P_m(o)^d$. Monotone
convergence gives $\sum_{v\to w}e_{vw}=P(o)^d$, with the sum over all
edges. Telescoping the limiting recursion down to level $m$ leaves
exactly the tail in \eqref{eq:tail}. The perturbation bound follows
by applying the reverse triangle inequality for the $\ell_d$ norm at
each node, starting at the bottom.
\end{proof}

For $d>1$ the same quantity has a formulation using probability measures.
With $\cP(X)$ the Borel probability measures on $X$, one has
\begin{equation}\label{eq:dual}
 P_d(X)=\sup_{\mu\in\cP(X)}
          \sum_{v\to w}h_v\,\mu(X_w)^{1-1/d}.
\end{equation}
Indeed, in a finite truncation split unit mass among the children with
probabilities $p_w$. The maximum of
$\sum_w p_w^{1-1/d}(P_m(w)+h_v)$ is precisely \eqref{eq:rec} by
H\"older duality. Iterating gives the finite formula. Every finite
mass assignment is realized by a measure supported on representatives.
Taking the supremum over truncations proves \eqref{eq:dual}.

\section{Selection by volume}

For a measurable set $A\subset\R^d$ write $|A|$ for its Lebesgue
measure. Use $N_t(A)=\{x:\dist_\infty(x,A)<t\}$ for the open
$t$-neighbourhood in the maximum norm. Separation in this norm gives
Euclidean separation.

\begin{lemma}\label{lem:carve}
Let $E$ be bounded and measurable, $0<m\le |E|$, and $0<t\le m^{1/d}$.
There is a measurable $A\subset E$ of measure $m$ with
\begin{equation}\label{eq:carve}
 |E\cap N_t(A)|\le m+C t m^{1-1/d},
\end{equation}
where $C$ depends only on $d$.
\end{lemma}

\begin{proof}
Put $a=m^{1/d}$. Translate the half-open cubical grid of side $a$ by
a uniform random vector in $[0,a)^d$. For each cube $Q$ put
\[
 p_Q=|E\cap Q|,\qquad c_Q=|E\cap(N_t(Q)\setminus Q)|.
\]
Integrating the number of enlarged cubes covering a point gives
\[
 \mathbb E\sum_Q c_Q
 =\big((1+2t/a)^d-1\big)|E|
 \le(3^d-1)(t/a)|E|.
\]
Fix a translation meeting this bound. Order the finitely many cubes
of positive $p_Q$ by increasing $c_Q/p_Q$. Take their intersections
with $E$ in this order up to mass $m$, using a cut perpendicular to
the first axis in the last cube to obtain the exact remaining mass.
Such a cut exists by continuity of the volume below a moving plane.

For the complete cubes the total exterior cost is at most
$(3^d-1)(t/a)m$, by the weighted average property of an initial segment.
For the last cube its full exterior shell has measure at most
$(3^d-1)t a^{d-1}$. Inside this cube the unchosen part within distance
$t$ of the chosen part lies in a slab of volume at most $ta^{d-1}$.
Adding these bounds gives \eqref{eq:carve}. The argument uses no
regularity of the boundary of $E$.
\end{proof}

\begin{lemma}\label{lem:finite}
Consider a finite tree with the heights above. Assign nonnegative
values $b_v$ at terminal vertices and compute $Q_v$ by
\eqref{eq:rec} with these terminal values. There is $A_d$ depending
only on $d$ with the following property. Starting from a nonempty
bounded measurable region $E$ of measure at least $(A_d Q_o)^d$, one
can assign nested nonempty measurable regions to the vertices.
Each terminal region has measure at least $(A_d b_v)^d$.
Regions of two children of $v$ have distance at least $h_v$.
\end{lemma}

\begin{proof}
Take $A_d\ge 2\max(1,C)$ with $C$ from Lemma~\ref{lem:carve}.
Suppose the region at $v$ has measure at least $(A_d Q_v)^d$.
For a child $w$ take
\[
          a=A_d(Q_w+h_v/2),\qquad m=a^d.
\]
We have $a\ge h_v$. Select mass $m$ in the unused region by
Lemma~\ref{lem:carve}, then remove its open $h_v$-neighbourhood from
that region. The measure spent is at most
\[
     a^d+C h_v a^{d-1}
          \le (a+A_d h_v/2)^d=A_d^d(Q_w+h_v)^d.
\]
The sum of these allowances is exactly $(A_d Q_v)^d$, so every
selection is possible. The selected mass is positive even for a
singleton child with $Q_w=0$. Repeating down the tree proves the lemma.
\end{proof}

\begin{proof}[Upper bound in Theorem~\ref{th:main}]
The finite selection alone does not force the diameters of descendant
regions to decrease to zero. We apply it on successive finite
truncations and localize only at their endpoints.

At a node $v$ start with a nonempty compact region $E_v$ of volume at
least $(2A_d P(v))^d$. At a singleton choose any one point.
Otherwise cover $E_v$ by $M$ closed cubes of diameter at most
$\epsilon$, where $\epsilon>0$ is prescribed for this step.
Take a truncation at a positive depth below $v$, sufficiently deep
that the nodes $w$ at its last level satisfy
\[
      2M^{1/d}\left(\sum_w P(w)^d\right)^{1/d}\le P(v).
\]
Apply Lemma~\ref{lem:tail} within this subtree. Use terminal values
$2M^{1/d}P(w)$ and give earlier leaves value zero. The new value
at $v$ is at most $2P(v)$.
Lemma~\ref{lem:finite} therefore supplies all these terminal regions
inside $E_v$ with the required separations.

For each nonsingleton terminal node $w$, one of the $M$ cubes meets
its region in measure at least $(2A_dP(w))^d$. Keep the closure of
this intersection and trim it to a compact subset $E_w$ of volume
exactly $(2A_dP(w))^d$ by cutting with a closed half-space.
For each singleton keep a point of its region. The sets remain in $E_v$ and all lower bounds on their mutual
distances survive taking closures.

Start at $o$ with $E_o=\Omega$ and use $\epsilon=2^{-j}$ in round
$j\ge1$. Each infinite branch now determines one point by nested
compactness. Each pair separates at its first split by at least the
rounded distance, giving \eqref{eq:lower}. After each round the finitely
many terminal cylinders form a clopen partition with image diameters
at most $2^{-j}$. This proves continuity. Each unfinished node after
round $j$ has depth at least $j$, and these nodes form an antichain.
By \eqref{eq:rec} their total retained volume is at most
$(2A_d)^d\sum_{|v|=j}P(v)^d$, which tends to zero by
Lemma~\ref{lem:tail}. Completed singletons add no volume. Thus the
compact image is null. Taking $\Omega$ to be a cube
of side $2A_dP(o)$ proves \eqref{eq:main}, with a single point sufficient
if $P(o)=0$.
\end{proof}

\section{Homogeneous trees and covering numbers}

Suppose every node at depth $j-1$ has $k_j\ge2$ children. Let
$n_0=1$, $n_j=k_1\cdots k_j$, and let $\delta_j>0$ be nonincreasing,
tending to zero in the infinite case. The distance of branches first
differing at level $j$ is $\delta_j$. We allow equal consecutive
distances. In the finite case all sums end at the last level.
Define
\begin{equation}\label{eq:tailradius}
 T_i=\sum_{j>i}(n_j/n_i)^{1/d}\delta_j,\qquad
 T_{j-1}=k_j^{1/d}(T_j+\delta_j).
\end{equation}

\begin{proposition}\label{prop:hom}
The minimum diameter up to dimensional factors for any level-$i$
cylinder is $T_i$. More precisely every noncontracting placement of
the cylinder has diameter at least $c_d T_i$. If $T_0<\infty$, a
single continuous placement has diameters at most $C_dT_i$ for
all cylinders simultaneously.
\end{proposition}

\begin{proof}
It suffices to show the lower bound at the root. Work through a
finite level $m$ and choose an image point from each terminal cylinder.
At depth $j$ take the minimum, over its cylinders, of the volume
radius of the $\delta_j/3$-neighbourhood of the chosen descendants.
This minimum $b_j$ satisfies $b_m\ge\delta_m/3$ and
\[
 b_j\ge k_{j+1}^{1/d} b_{j+1}+(\delta_j-\delta_{j+1})/3
\]
by disjointness and Brunn--Minkowski. If $D$ is the image diameter,
$D+\delta_1/3\ge n_1^{1/d}b_1$. Thus
\[
 D\ge \frac13\sum_{j=1}^m
       (n_j^{1/d}-n_{j-1}^{1/d})\delta_j
   \ge \frac{1-2^{-1/d}}3\sum_{j=1}^m n_j^{1/d}\delta_j .
\]
This argument requires no continuity.

For the upper bound start with an axis-parallel cube of side $6T_0$.
At depth $j-1$, cut each parent box into $k_j$ equal-volume boxes
of aspect ratio at most three. To do so, split along a longest side
in the ratio $\lfloor k/2\rfloor:\lceil k/2\rceil$ whenever $k>1$
pieces remain, and repeat on both parts with their respective quotas.
The new length is between a third and two thirds of the longest
side, so the ratio bound persists. Put $u_j=T_j+\delta_j$. Before
shrinking, every child box has volume $(6u_j)^d$ and each side lies
between $2u_j$ and $18u_j$. Shrink each box about its centre by
$T_j/u_j$, allowing collapse to a point at the last level.
Each face moves inward by at least $\delta_j$, so sibling boxes
are separated by at least $2\delta_j$ in some coordinate.
The resulting boxes have volume $(6T_j)^d$ and maximum side at most
$18T_j$. Their nested limits define the required map, denoted by $H$.
\end{proof}

\subsection*{Two thresholds for identical covering numbers}
Fix $d\ge2$, put $b=2^d$ and take $\beta\ge0$. Set
\[
          \delta_j=2^{-j}(j+1)^{-\beta},
          \qquad m_j=b^j-b^{j-1},\qquad j\ge1 .
\]
In the uniform tree $U$ each vertex has $b$ children. In the spine tree
$S$ the unique continuing vertex at step $j$ has $m_j$ singleton
children and one continuing child. Take the boundary of each tree,
including the terminal points and the infinite spine in $S$, with
distance $\delta_j$ at the first split $j$ between two points. Each
boundary is compact, since any sequence has a subsequence stabilizing
on every finite partition and the cell diameters tend to zero.

Both partitions have $b^j$ nonempty cells after split $j$. In $S$
the count is $1+\sum_{i=1}^j m_i=b^j$. For
$\delta_{j+1}\le r<\delta_j$ these cells are exactly the distinct
closed balls of radius $r$. For $r\ge\delta_1$ a single ball suffices.
This proves equality of the covering numbers for every positive
radius, including the jump radii. Write $U_J,S_J$ for truncations
obtained by replacing each cell after split $J$ by one point.

\begin{proposition}\label{prop:pair}
Uniformly for $J\ge1$ and $\beta\ge0$,
\begin{equation}\label{eq:pair}
\begin{aligned}
 \sD_d(U_J)&\asymp_d\sum_{j=1}^J (j+1)^{-\beta},\\
 \sD_d(S_J)&\asymp_d
 \left(\sum_{j=1}^J (j+1)^{-d\beta}\right)^{1/d}.
\end{aligned}
\end{equation}
The same estimates hold for the infinite boundaries and for
$\sD_d^{\,\mathrm{bij}}$. In particular,
\[
    \sD_d(U)<\infty\ \Longleftrightarrow\ \beta>1,
    \qquad
    \sD_d(S)<\infty\ \Longleftrightarrow\ \beta>1/d .
\]
\end{proposition}

\begin{proof}
Since $\delta_{j+1}\le\delta_j/2$, rounding each height up to a power
of two preserves every split. By monotonicity and homogeneity of
\eqref{eq:rec}, the rounded recursion lies between the original one
and twice its value, with a single factor of two for the entire tree.
Theorem~\ref{th:main} thus permits the use of the original heights.
In $U_J$ each step takes $p$ to $b^{1/d}(p+\delta_j)$.
Starting at zero and iterating backwards gives the root value
$\sum_{j=1}^J b^{j/d}\delta_j=\sum_{j=1}^J(j+1)^{-\beta}$.

In $S_J$ set $p_{J+1}=0$. The recursion at step $j$ is
\[
 p_j=\big\|\big(m_j^{1/d}\delta_j,\,p_{j+1}+\delta_j\big)\big\|_d .
\]
Omitting the added $\delta_j$ in every second coordinate gives a
lower bound $L_J$ for $p_1$. Taking $d$th powers then gives
\[
 L_J^d=\sum_{j=1}^J m_j\delta_j^d
      =(1-2^{-d})\sum_{j=1}^J(j+1)^{-d\beta}.
\]
By the reverse triangle inequality each step is $1$-Lipschitz in
$p_{j+1}$. Restoring each omitted term therefore changes the root by
at most that term. Since $L_J\ge m_1^{1/d}\delta_1\ge\delta_1$,
\[
 L_J\le p_1\le L_J+\sum_{j=1}^J\delta_j
        \le L_J+2\delta_1\le3L_J.
\]
This proves \eqref{eq:pair}. Taking increasing limits in the recursion
and applying Theorem~\ref{th:main} to the infinite boundaries proves
the same comparisons there. The series $\sum_{j\ge1}(j+1)^{-s}$
converges exactly for $s>1$, giving both strict thresholds.
\end{proof}

At $\beta=1/d$ the orders in \eqref{eq:pair} are
$J^{1-1/d}$ and $(\log(J+1))^{1/d}$, respectively. At $\beta=1$
they are $\log(J+1)$ and $1$. Thus throughout $1/d<\beta\le1$ only
the spine tree admits a bounded placement. For the opening example
the unrounded root values at $J=80$ are $3.977825$ and $0.995929$
to six decimal places. These values compare the two recursions.
The constants relating them to optimal diameters come from
Theorem~\ref{th:main}.

\section{Moving all the branches}

We retain the homogeneous tree, its boundary $X$ and the map $H$ in
Proposition~\ref{prop:hom}. An automorphism $\sigma$ permutes the nodes
at every depth compatibly with the parent maps. Give the group of these
automorphisms the topology of agreement through finite levels.

\begin{theorem}\label{th:motion}
Let $d\ge2$ and $T_0<\infty$. For every $\sigma$ there is a continuously
differentiable path $F_\sigma:[0,1]\to C(X,\R^d)$, in the uniform norm,
with endpoints $H$ and $H\circ\sigma$. Its endpoint derivatives vanish.
Uniformly in $\sigma$ and $t$,
\begin{align}
 |F_\sigma(t,x)-F_\sigma(t,y)|&\ge r(x,y),\label{eq:dyn1}\\
 \diam F_\sigma(t,X_v)&\le C_dT_i\qquad (|v|=i),\label{eq:dyn2}\\
 \|F_\sigma(t)\|_\infty+\|\partial_t F_\sigma(t)\|_\infty
                 &\le C_d T_0.\label{eq:dyn3}
\end{align}
Here $H$ is centred at the origin. The paths can be chosen continuously
in $\sigma$ in the $C^1$ norm. For bounded branching they can be chosen
smooth in time, with all positive-order derivatives zero at the endpoints.
\end{theorem}

The proof routes all parents of one level in parallel. The next level
starts once those parents have placed their children. A single global
dilation provides space for every stage.

\begin{lemma}\label{lem:route}
Fix $d\ge2$. Two labelled configurations of $k\ge2$ centres in a cube
$[-R,R]^d$, with pairwise Euclidean separations at least $1000d\,u$
in either configuration, can be joined while keeping separations
at least $40\sqrt d\,u$. Here $u>0$. In unit time the centres have
speed $O_d(R)$ and stay in $[-C_dR,C_dR]^d$. The paths can be smooth
and flat at both endpoints. If $R/u$ is bounded, all fixed-order
derivatives have bounds $O_{d,m,R/u}(R)$.
\end{lemma}

\begin{proof}
Round centres to the nearest vertices of a grid of mesh $a=100\sqrt d\,u$,
moving along straight segments. Each displacement is at most $50d\,u$.
The rounded vertices are distinct within each configuration.
Enclose both sets in a grid of side $N=O_d(R/u)$ vertices, and extend
the assignment to a permutation by adding dummy labels.

On a $d$-dimensional grid of side $N$, every permutation can be routed
by $O_d(N)$ matchings of adjacent vertices. For completeness, a path
takes at most $N$ matchings by odd-even transposition sorting
\cite{ACG}. Index the parallel first-coordinate lines by the other
$d-1$ coordinates. A token gives an edge from its initial line to its
destination line in a regular bipartite multigraph of degree $N$.
By repeated use of Hall's theorem colour the edges with $N$ perfect
matchings. Route within each line to put each token at the first
coordinate of its colour. Within each resulting slice route to the
correct line by induction. Finish with one more routing on the lines.

Split each grid matching by edge direction and the coordinates of the
lower endpoint modulo four. This takes at most $d4^d$ rounds.
In one round exchange the endpoints of each selected edge by opposite
semicircles of radius $a/2$ about its midpoint in a coordinate plane
containing the edge. Distinct moving midpoints are at least $4a$ apart.
Every other grid vertex is at distance at least $\sqrt5\,a/2$ from
the midpoint, and the two exchanged centres remain $a$ apart.
These estimates give the stated separation. Reverse the rounding at
the target. Use equal time slots for the rounds and a fixed smooth
increasing rescaling flat at its endpoints on every segment or arc.
The speed is $O_d(Na)=O_d(R)$. Higher derivative bounds follow from the
same rescaling for bounded $N$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:motion}]
Let $c_v$ be the centre of the box of $v$ in the static construction.
Use constants depending on the dimension, $D=500d$ and $B>D$, with $B$ to be
fixed below. In a state indexed by depth $i$, every branch $x$ with
prefix $v$ at that depth occupies
\begin{equation}\label{eq:state}
                  B c_{\sigma v}+H(x)-c_v .
\end{equation}
The initial state is $H$. The descendants of $v$ thus form a translated
copy of the original arrangement. The box at $\sigma v$ dilated by $B$
about the global origin contains a cube of half-side $BT_i$ about its
centre whenever $T_i>0$.

Consider the passage from depth $j-1$ to $j$ in the coordinates of a
parent $v$, with origin at $Bc_{\sigma v}$. For each child $w$ put
\[
       p_w=c_w-c_v,\qquad q_w=c_{\sigma w}-c_{\sigma v}.
\]
Carry its entire descendant set by translation with centre initially
$p_w$. The offsets of its points from that centre have maximum norm
at most $9T_j$. Perform the following three operations.
\begin{enumerate}
\item Dilate just the centres from $p_w$ to $Dp_w$. For any two children
a separating coordinate in their original boxes keeps its sign and the
gap cannot decrease.
\item Route the centres from $Dp_w$ to $Dq_w$ by Lemma~\ref{lem:route}
with $u=u_j$ and $R=9DT_{j-1}$. Indeed each original or target pair
of child centres differs by at least $2u_j$ in some coordinate.
The route separates any two translated descendant sets by at least
$40\sqrt d\,u_j-18\sqrt d\,T_j\ge\delta_j$.
\item Dilate the centres from $Dq_w$ to $Bq_w$. Their separation in a
target separating coordinate is at least $2Du_j$. The two sets of
offsets together cost at most $18T_j$ in that coordinate, so the
required gap holds even if the two parent boxes have different shapes.
\end{enumerate}

For the first two operations all positions are within maximum distance
$C'_dT_{j-1}$ of the origin in parent coordinates, independently of
$B$. Choose $B>\max(C'_d,D,10)$. In the last operation the final
centre $Bq_w$ lies in the dilated target parent box at distance at least
$Bu_j$ from each face, by the pre-shrink half-sides of the child box.
The final translated set therefore lies in that parent box. Convexity
keeps it there during the entire last operation. Thus different
parents can work simultaneously inside disjoint dilated boxes. Those
boxes are separated by at least the prescribed distance at their
first split, since $\sigma$ preserves prefixes. The new state is
exactly \eqref{eq:state} at depth $j$.

A cylinder at depth $i$ moves by translation before stage $i+1$.
Thereafter it stays in its dilated target box. This proves the diameter
bound and the separation conditions throughout these stages. After
the last stage the map is $BH\circ\sigma$. For infinitely many stages
this is the uniform limit since $T_j\le 2^{-j/d}T_0$. Return to
$H\circ\sigma$ by a smooth homothety from factor $B$ to one, preserving
all the bounds.

For the time parametrization use the first half of the interval for
the stages and the second half for the final homothety. Give stage $j$
a time proportional to $j^{-2}$, normalized over all existing stages.
Use equal thirds for its operations with smooth endpoint rescalings.
The speed in stage $j$ is at most $C_d j^2 T_{j-1}$. These bounds tend
to zero in the infinite case. The derivatives therefore extend
continuously by zero at the accumulation time, and integration gives
differentiability there in the uniform norm. When the branching is
bounded, $R/u_j=9Dk_j^{1/d}$ is bounded. The derivative of order $m$
is then bounded in stage $j$ by $C_{d,m,\sup k_i}j^{2m}T_{j-1}$,
again tending to zero.

Fix the finite routing choices for every finite assignment.
Automorphisms agreeing through level $i$ have identical paths through
stage $i$. During later stages their positions differ by $O_d(T_i)$
on each branch, and both stage speeds tend uniformly to zero.
During the final homothety both the position and velocity differences
are $O_d(T_i)$ by the static diameter bound. This proves the claimed
continuous dependence.
\end{proof}

\section{Distortion and compatible roots in CGI}\label{sec:cgi}

\begin{corollary}
For a homogeneous boundary with at least two branches the infimum of
bi-Lipschitz distortions into $\R^d$ is comparable, up to dimensional
constants, to
\[
                 \sup_{j\ge1} T_{j-1}/\delta_j .
\]
For $d\ge2$ the same comparison holds if the placement must move to
its relabelling by any prescribed automorphism while maintaining that
distortion bound throughout the motion.
\end{corollary}

\begin{proof}
Normalize the inverse Lipschitz constant to one. Proposition~\ref{prop:hom}
gives a lower bound for the image diameter of every parent cylinder,
whose original diameter is $\delta_j$. For the upper bound, branches
first splitting at level $j$ stay inside one level-$(j-1)$ cylinder.
Apply the same proposition or Theorem~\ref{th:motion}.
\end{proof}

\subsection*{One complex reading for an entire tower of roots}
In the CGI series, \cite{CGI28} studies which root multipliers
can be recovered from winding data. The obstruction in \cite{CGI32}
concerns making a countable family of roots single valued on an
ordinary covering. Here the input already specifies a compatible
root state. We ask for the range of a continuous complex coordinate
that separates these states while the base point makes a full turn.

Fix a strictly increasing chain $1=n_0\mid n_1\mid n_2\mid\cdots$.
Over $e^{2\pi it}$ the roots and their labels satisfy
\[
 w_j=\exp(2\pi i(t+x_j)/n_j),\qquad
 x_j\in\mathbb Z/n_j\mathbb Z,\qquad x_{j+1}\equiv x_j\pmod{n_j}.
\]
Thus $w_{j+1}^{n_{j+1}/n_j}=w_j$. The label space $X$ is the
inverse limit of these residue sets. Since $w_j(1,x)=w_j(0,x+1)$,
the identification after one turn is $(1,x)\sim(0,\sigma x)$,
where $\sigma x=x+1$ at every level.

Take nonincreasing gaps $\delta_j>0$ tending to zero. A reading is
a continuous $F:[0,1]\times X\to\mathbb C$ with
$F(1,x)=F(0,\sigma x)$ and
\[
       |F(t,x)-F(t,y)|\ge\delta_j\quad\text{whenever }x_j\ne y_j .
\]
For a finite chain ending at $J$, use only the first $J$ gaps.
Let $R$ be the infimum of $\sup_{t,x}|F(t,x)|$ over such readings,
with the same empty-set convention as in Section~1.

\begin{corollary}\label{cor:cgi}
For finite and infinite chains,
\[
                  R\asymp \sum_{j\ge1}\sqrt{n_j}\,\delta_j ,
\]
with absolute comparison constants and the sum taken over the
available levels. When the sum is finite, one can also bound the
speed per turn by an absolute constant times the same sum.
\end{corollary}

\begin{proof}
At a given $t$, branches form a homogeneous tree with
$k_j=n_j/n_{j-1}$ children per vertex at step $j$. For each pair the
first differing level imposes the strongest gap. Apply
Proposition~\ref{prop:hom} in $\R^2$ to its first-difference metric.
The image diameter at that time is at least a constant times
$T_0=\sum_j\sqrt{n_j}\delta_j$ and at most twice the uniform radius.
This lower bound already holds on one fibre. Conversely, addition
of one respects all reduction maps, so $\sigma$ is a tree
automorphism. When $T_0<\infty$, Theorem~\ref{th:motion} gives
$F_\sigma$ with the required gaps and matching endpoints. Its
endpoint derivatives vanish, and its radius and speed are both
$O(T_0)$.
\end{proof}

For example, with successive square roots $n_j=2^j$, a turn sends
the labels $(1,3,7)$ modulo $(2,4,8)$ to $(0,0,0)$. More generally,
let $\delta_j=j^{-\beta}/\sqrt{n_j}$ with $\beta\ge0$. Through $J$
levels the radius has order
\[
 \sum_{j=1}^J j^{-\beta}\asymp_\beta
 \begin{cases}
   J^{1-\beta} & 0\le\beta<1,\\
   \log(J+1) & \beta=1,\\
   1 & \beta>1 .
 \end{cases}
\]
Hence a bounded reading of the infinite tower exists exactly when
$\beta>1$. At $\beta=0$ each separate level gives only a constant
packing lower bound, while the simultaneous radius grows linearly
in $J$. The result controls motion around the circle with a known base
point. Holomorphic dependence on a complex base variable is an
additional requirement.

\section*{Reproducibility}
In the ancillary directory \texttt{anc/}, run
\texttt{python3 -B verify.py} to repeat the finite checks and compare
the outputs with the supplied logs. These checks cover the tree
recursions, volume selections, permutation routing and compatible
residue labels. The infinite statements use the proofs above.

\section*{Research direction, AI assistance and human review}
Rui Hao directed the research on geometric separation of branching spaces and compatible roots in the Complex Geometry of Integers program. He approved the comparison of the two trees and the inclusion of the critical exponents for both families.

OpenAI's ChatGPT and Codex assisted with the mathematical development, including the tree recursion, the constructions for separation and motion, and the proof of the two critical exponents. They also assisted with the literature review, proof checks, numerical examples, verification programs and manuscript preparation. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.

\end{document}